\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{hypothesis}[theorem]{Standing data}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[Two shapes of maximal degree $147$ in the plane Jacobian problem]{Two shapes of maximal degree $147$ in the plane Jacobian problem:\\ exclusion of the degree pairs $(147,98)$ and $(98,147)$ with corners $(7,42)$ and $(13/7,6)$}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{20 November 2026}
\begin{abstract}
In the list of Guccione, Guccione, Horruitiner and Valqui of the possible shapes of a
counterexample to the plane Jacobian conjecture with degrees at most $150$, two shapes have
starting corner $(7,42)$ and final corner $(13/7,6)$: the standard $(3,2)$-pairs of degrees
$(147,98)$ and the standard $(2,3)$-pairs of degrees $(98,147)$. We show that no such pair
exists, the pair being normalised as in Corollary 5.21 of Guccione--Guccione--Valqui; no assumption is made on the
polynomial attached to the starting corner, of which an arithmetic argument on regular corners
shows that it has a single root. The two sides of the Newton
polygon are described by the results of Guccione--Guccione--Valqui, and in suitable
polynomial coordinates the pair is confined to an explicit finite system of polynomial
equations. Its leading part is a pair of polynomials of degrees $18$ and $12$ in one variable
with $u_3^2-w_2^3$ of degree $7$; up to the symmetries of the system there are exactly six such
pairs, conjugate over a number field of degree $6$. Over that field the remaining equations
are solved by three steps of linear algebra, and the $46$ compatibility conditions,
polynomials in six unknowns, generate the unit ideal. The computation is exact and is
reproduced by an ancillary script (SymPy, python-flint, PARI, and Singular for the Gr\"obner
bases). All statements are proved relative to the cited results. Nothing in this note has been
checked by a third party.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L=K[x,y]$,
$[P,Q]=P_xQ_y-P_yQ_x$ and $(m,n)$ is $(3,2)$ or $(2,3)$. We use the notation of \cite{GGV1}:
for a weight $(\rho,\sigma)$, $v_{\rho,\sigma}$ is the weighted degree, $\ell_{\rho,\sigma}$ the
leading form, $\st_{\rho,\sigma}$ and $\en_{\rho,\sigma}$ its end points;
$L^{(l)}=K[x^{\pm1/l},y]$. \emph{Standard $(m,n)$-pairs}, their \emph{starting triple} and
their \emph{regular corners} are defined in \cite[Definitions 4.3, 6.2, 5.5]{GGV1}. Put
$t:=xy^7$.

\begin{hypothesis}\label{data}
$(P,Q)$ is a standard $(m,n)$-pair in $L$ with $[P,Q]=J\in K^\times$, $\deg P=49m$,
$\deg Q=49n$, starting triple $\bigl((7,42),(1,0),(7,-1)\bigr)$, and
$(-1,1)<\operatorname{Succ}_P(1,0)<(-1,0)$ as in \cite[Corollary 5.21(4)]{GGV1}. Thus:
\begin{enumerate}[label=(D\arabic*),leftmargin=3em]
\item the support of $P$ lies in $\{(i,j):7i-j\le 7m\}$, that of $Q$ in $\{7i-j\le 7n\}$, and
\[
\ell_{7,-1}(P)=\lambda_P\bigl(x\,h(t)\bigr)^m,\qquad \ell_{7,-1}(Q)=\lambda_Q\bigl(x\,h(t)\bigr)^n,
\qquad \lambda_P,\lambda_Q\in K^\times,
\]
with $h\in K[t]$ monic of degree $6$, $h(0)\ne0$
\cite[Proposition 6.1, Theorem 7.6(2), Remark 3.1]{GGV1}.
\end{enumerate}
\end{hypothesis}
\begin{theorem}\label{main}
There is no pair $(P,Q)$ as in Standing data~\ref{data}, neither for $(m,n)=(3,2)$ nor for
$(m,n)=(2,3)$.
\end{theorem}
\begin{lemma}\label{roots}
In the situation of Standing data~\ref{data}, $h=(t-c)^6$ with $c\in K^\times$.
\end{lemma}
\begin{proof}
In $L^{(7)}$, with $\tilde t:=x^{1/7}y$, one has $\ell_{7,-1}(P)=\lambda_Px^m\,h(\tilde t^7)^m$, and
$h(\tilde t^7)$ has $42$ roots counted with multiplicity, at least $7$ of them distinct, so
$\ell_{7,-1}(P)$ has more than one factor; moreover $[\ell_{7,-1}(P),\ell_{7,-1}(Q)]=0$ by (D1)
and $v_{1,-1}(\st_{7,-1}(P))=v_{1,-1}(m,0)=m>0$. A root of $h$ of multiplicity $k$ gives roots of
multiplicity $km$ of $h(\tilde t^7)^m$. By \cite[Propositions 5.16, 5.18]{GGV1} some root
satisfies inequality (5.9) of \cite[Proposition 5.18]{GGV1},
$km\ge\frac{m}{l}\frac{a\rho+bl\sigma}{\rho+\sigma}=\frac{7m}6$ (with $l=1$, $(a,b)=(7,42)$,
$(\rho,\sigma)=(7,-1)$), so $k\ge2$; conversely every root of multiplicity $k\ge2$ satisfies it,
since $km\ge2m>\frac{7m}6$. For each such root \cite[Proposition 5.18]{GGV1} gives an $(m,n)$-pair in $L^{(7)}$ with a regular corner at
$A:=(1,0)+k(1/7,1)=\bigl((7+k)/7,k\bigr)$, of direction smaller than $(7,-1)$. We follow it as
in the proof of \cite[Proposition 5.19]{GGV1}: in Case III, \cite[Proposition 5.17]{GGV1} gives
$\rho'\mid7$, and the translation $y\mapsto y+\lambda'x^{\sigma'/\rho'}$ produces an $(m,n)$-pair
in $L^{(7)}$ with a regular corner at the same point $A$ and a smaller direction; after
finitely many steps Case I or Case II occurs, at the point $A$ and in $L^{(7)}$. Assume
$2\le k\le5$. Case II is excluded by \cite[Proposition 5.14(4)]{GGV1}, which requires
$\gcd(7+k,k)=\gcd(7,k)>1$. In Case I, for the pair $(P',Q')$ and the direction $(\rho'',\sigma'')$
reached, $v_{\rho'',\sigma''}(P')+v_{\rho'',\sigma''}(Q')=\rho''+\sigma''$
\cite[Proposition 1.13]{GGV1} and $\en(P')=mA=\frac mn\en(Q')$ \cite[Corollary 5.7(2)]{GGV1}, so
$5\bigl(\frac{7+k}7\rho''+k\sigma''\bigr)=\rho''+\sigma''$, that is
$(\rho'',\sigma'')=\bigl(7(5k-1),-(5k+28)\bigr)$, which is primitive for $k=2,3,4,5$ (the pairs
are $(63,-38)$, $(98,-43)$, $(133,-48)$, $(168,-53)$), with $\rho''+\sigma''=5(6k-7)$,
$v(P')=m(6k-7)$ and $v(Q')=n(6k-7)$. By \cite[Proposition 5.13]{GGV1}, either (a)
$\frac1m\st(P')=(s/7,0)$ with $s\in\mathbb Z$, whose value $(5k-1)s$ would equal $6k-7$, which
is impossible since $6k-7$ is not a multiple of $5k-1$ for $2\le k\le5$; or (b) the starting
point of $P'$ or of $Q'$ is $(k'/7,0)$ with $k'\in\mathbb N$, of value $(5k-1)k'$, which would
equal $2(6k-7)$ or $3(6k-7)$, that is $9k'\in\{10,15\}$, $14k'\in\{22,33\}$,
$19k'\in\{34,51\}$ or $24k'\in\{46,69\}$, which has no solution. Hence every root of $h$ of
multiplicity at least $2$ has multiplicity $6$, and since some root has multiplicity at least
$2$ and $\deg h=6$, $h=(t-c)^6$; $c\ne0$ as $h(0)\ne0$.
\end{proof}
\begin{remark}\label{rshape}
The line through $(7,42)$ and $(13/7,6)$ has direction $(7,-1)$ and meets the horizontal axis
at $(1,0)$, and $(13/7,6)=(1,0)+6(1/7,1)$; by Lemma~\ref{roots} and Lemma~\ref{corner} below,
every pair as in the standing data has the corners $(7,42)$ and $(13/7,6)$, and these are the
two shapes of \cite[Section 6]{GGV4} with these corners. Theorem~\ref{main} thus needs no
assumption on $h$ beyond (D1). Apart from the preprint recalled below, we found no exclusion of these two shapes in the literature we searched; their novelty is not otherwise
verified. The preprint \cite{GGHV17} of the four authors discards all cases with
$\max\{\deg P,\deg Q\}\le150$ except $(75,125)$, using a formula for the intersection number of a
Jacobian pair; in the later version of that work \cite{GGHV19} only an inequality is obtained, and
the authors state that the infinite families cannot be discarded in this way. They treat in
\cite{GGHV22} the shapes of degree below $125$ and obtain the
bound $108$.
\end{remark}

\section{The left side}
\begin{lemma}\label{left}
There are $\gamma_2,\dots,\gamma_5\in K$ such that
\[
\hat P(z,v):=P\Bigl(zv^6+\sum_{s=2}^5\gamma_sv^s,\,v^{-1}\Bigr),\qquad
\hat Q(z,v):=Q\Bigl(zv^6+\sum_{s=2}^5\gamma_sv^s,\,v^{-1}\Bigr)
\]
are polynomials in $z,v$. Then $\hat P$ has total degree $7m$ with homogeneous part of degree
$7m$ equal to $\lambda_P\bigl(z(z-cv)^6\bigr)^m$, $\hat Q$ has total degree $7n$ with homogeneous
part of degree $7n$ equal to $\lambda_Q\bigl(z(z-cv)^6\bigr)^n$, and
\[
\hat P_z\hat Q_v-\hat P_v\hat Q_z=-J\,v^4 .
\]
\end{lemma}
\begin{proof}
The argument is the one of \cite[Section 4, Case $(7,21)$]{GGHV22}; we give it in detail.
By Lemma~\ref{roots}, $h=(t-c)^6$. Apply the flip $\psi_1$ of \cite[Section 6]{GGV1} (as used in \cite[Section 8]{GGV1}), so that the weight $(7,-1)$ becomes
$(\rho_0,\sigma_0)=(-1,7)$, with $\st_{\rho_0,\sigma_0}=m(42,7)$ and $\en_{\rho_0,\sigma_0}=m(0,1)$
for the flipped $P$, and $\frac1m\st(P)=\frac1n\st(Q)=(42,7)$. Let $F$ be the element of
\cite[Theorem 2.6]{GGV1} for $(\rho_0,\sigma_0)$; then $v_{-1,7}(F)=6$. If $\st(F)=(1,1)$ then
$\en(F)\ne(1,1)$, since $F$ is not a monomial \cite[Remark 2.5]{GGV1}, so
$\en(F)\sim\en(P)\sim(0,1)$ and $\en(F)=(0,6/7)$, which is impossible; hence
$\st(F)\sim(42,7)$, so $\st(F)=(36,6)=\frac67(42,7)$ and $q=7$ in
\cite[Corollary 7.4]{GGV1}. That corollary applies to the flipped pair (its hypotheses hold
with $(a/l,b)=(42,7)$, and $\rho_0+\sigma_0>0$), and to every pair obtained from it by a
translation of the second variable by a Laurent monomial in the first which leaves
$\ell_{\rho_0,\sigma_0}$ unchanged: such a pair lies in $L^{(1)}$, the degrees $v_{1,1}$,
$v_{0,1}$ of the flipped pair are unchanged, and so is $F$ (the element $G_0$ of
\cite[Theorem 2.6]{GGV1} can be kept, and $(0,6/7)$ is excluded in $L^{(1)}$ as well). It
yields: for every weight $(\rho,\sigma)$ between $(1,-6)$ and $(\rho_0,\sigma_0)$ at which the
pair has an edge, and such that the value of $P$ is positive at all weights from
$(\rho,\sigma)$ to $(\rho_0,\sigma_0)$, the edge form of $P$ is a power $R^{7m}$.

In the original variables, consider the weights $(-s,1)$ with $s<6$. The point
$(7m,42m)=\en_{7,-1}(P)$ is the starting point of the edge of $P$ at
$\operatorname{Succ}_P(1,0)$: an edge with a direction strictly between $(7,-1)$ and $(1,1)$
starting at $(7m,42m)$ would end at a point with $v_{1,1}>49m=\deg P$
\cite[Remark 1.8]{GGV1}, and by the condition on $\operatorname{Succ}_P(1,0)$ there is no
direction of $P$ in $](1,0),(-1,1)]$; then \cite[Proposition 3.7]{GGV1} applies. As long as
$(7m,42m)$ is the starting point of an edge of weight $(-s,1)$ with $s<6$, the value of $P$
there is $7m(6-s)>0$, the point $(7m,42m)$ is leading at all weights from $(7,-1)$ to
$(-s,1)$, where the value of $P$ is therefore positive as well, and the edge form is a power
$R^{7m}$ with $R$ a $(-s,1)$-homogeneous element of $K[x,y^{\pm1}]$ whose only possible
monomials are $xy^6$ and $y^{6-s}$; so the form is $(xy^6-\gamma y^{6-s})^{7m}$ up to a constant,
$s\in\mathbb Z$, and $s\ge2$ by the condition on $\operatorname{Succ}_P(1,0)$, that is
$s\in\{2,3,4,5\}$. The translation $x\mapsto x+\gamma y^{-s}$ removes this edge and leaves
unchanged the leading forms at the weights between $(7,-1)$ and $(-s,1)$, while the
$(-s,1)$-form becomes the monomial $x^{7m}y^{42m}$ (\cite[Proposition 3.9]{GGV1}, applied after
the flip); so the next edge starting at $(7m,42m)$, if any, has a larger $s$. After at most four
such translations ($s=2,3,4,5$ in this order; we write $\gamma_2,\dots,\gamma_5$ for the
constants, which may be $0$) no edge of weight $(-s,1)$, $s<6$, starts at $(7m,42m)$. Since the
weight $(-6,1)$ lies within a half-turn of $(7,-1)$, the point $(7m,42m)$ is then still leading
for $(-6,1)$ \cite[Remark 2.10, Proposition 3.7]{GGV1}; hence every monomial $x^iy^j$ of the
translated $P$ satisfies $j\le 6i$, that is, $x^iy^j=z^iv^{6i-j}$ is a monomial in $z=xy^6$,
$v=y^{-1}$.

A translation $x\mapsto x+\gamma y^{-s}$, $2\le s\le5$, replaces $x^iy^j$ by monomials
$x^{i-r}y^{j-sr}$ of $(7,-1)$-weight $7i-j-(7-s)r$, so (D1) holds for the translated pair with
the same leading forms. Since $x^iy^j=z^iv^{6i-j}$ has $7i-j=i+(6i-j)$, the bound
$7i-j\le7m$ is the bound on the total degree in $z,v$, and for $x=zv^6$, $y=v^{-1}$ one has
$t=zv^{-1}$ and $x(t-c)^6=z(z-cv)^6$, which gives the homogeneous parts of top degree (that $\hat Q$ is a polynomial is shown
below). The
Jacobian follows from $dx\wedge dy=-v^4\,dz\wedge dv$.

For $Q$: for the pair obtained after the translations and $5\le s<6$, the values of $P$ and $Q$
are positive, because $(7m,42m)$ and $(7n,42n)$ are in the supports; the leading forms commute
by \cite[Proposition 1.13]{GGV1} (the sum of the values exceeds $1-s$), so $\ell_{-s,1}(Q)$ is
proportional to a power of the monomial $\ell_{-s,1}(P)$ \cite[Proposition 2.1(2)]{GGV1}, hence a
monomial at a point $(i_0,6i_0)$ of the support of the translated $Q$; by (D1), which holds for
the translated pair as shown above, every point $(i,6i)$ of this support has $7i-6i\le7n$, that
is $i\le7n$, and $(7n,42n)$ belongs to it, so $i_0=7n$ by maximality of the value
$i(6-s)$ on such points, and $j-si\le7n(6-s)$ on the support of the translated $Q$.
Letting $s$ tend to $6$ gives $j\le6i$ there.
\end{proof}

\section{The right side}
Write $X:=x^{1/7}$, so that $L^{(7)}=K[X^{\pm1},y]$.
\begin{lemma}\label{corner}
There is $\lambda\in K^\times$ with $\lambda^7=c$ such that, with
\[
Y:=\eta+\lambda X^{-1},\qquad
P_1(X,\eta):=P\bigl(X^7,Y\bigr),\qquad Q_1(X,\eta):=Q\bigl(X^7,Y\bigr),
\]
and with the weight $W(X^i\eta^j):=i-2j$, every monomial of $P_1$ has $W\le m$ and every
monomial of $Q_1$ has $W\le n$.
\end{lemma}
\begin{proof}
In $\tilde t:=x^{1/7}y$ one has $\ell_{7,-1}(P)=\lambda_Px^m(\tilde t^7-c)^{6m}$, so every root
$\lambda$ of $\tilde t^7=c$ has multiplicity
$6m>\frac{m}{l}\frac{a\rho+bl\sigma}{\rho+\sigma}=\frac{7m}{6}$ (with $l=1$, $(a,b)=(7,42)$,
$(\rho,\sigma)=(7,-1)$). By \cite[Proposition 5.18]{GGV1} the automorphism
$\varphi(y)=y+\lambda x^{-1/7}$ gives an $(m,n)$-pair $(\varphi P,\varphi Q)$ in $L^{(7)}$ with a
regular corner at $A_1:=(1,0)+6(1/7,1)=(13/7,6)$, of direction $(\rho',\sigma')<(7,-1)$. We
follow this corner as in the proofs of \cite[Proposition 5.19]{GGV1} and of
Lemma~\ref{roots}: Case III steps keep the point $A_1$ and the ring $L^{(7)}$, since
$\rho'\mid7$ \cite[Proposition 5.17]{GGV1}, and lower the direction, and after finitely many
steps Case I or Case II occurs. Case II is impossible at every step, because
\cite[Proposition 5.14(4)]{GGV1} requires $\gcd(13,6)>1$, a condition on the point $A_1$ only.
In Case I,
$v_{\rho,\sigma}(P_1)+v_{\rho,\sigma}(Q_1)=\rho+\sigma$ \cite[Proposition 1.13]{GGV1}, while
$\en(P_1)=mA_1=\frac mn\en(Q_1)$ \cite[Corollary 5.7(2)]{GGV1}. Hence
$m(\tfrac{13}{7}\rho+6\sigma)=\tfrac m5(\rho+\sigma)$, that is $(\rho,\sigma)=(7,-2)$,
$v(P_1)=m$, $v(Q_1)=n$. A Case III direction would lie strictly between the direction $(7,-2)$ of the final Case I corner, which
is determined by the point $A_1$, and $(7,-1)$; no direction $(\rho',\sigma')$ with
$\rho'\in\{1,7\}$ and $\sigma'\in\mathbb Z$ does, since $-2<7\sigma'/\rho'<-1$ has no solution. So
Case I occurs for $(\varphi P,\varphi Q)$ itself, with $(\rho,\sigma)=(7,-2)$, and
$v_{7,-2}(x^{i/7}y^j)=i-2j$.
\end{proof}

\section{Common coordinates}
Let $\mathcal A$ be the set of formal sums $\sum c_{ij}X^i\eta^j$ ($i\in\mathbb Z$,
$j\ge0$) such that, for every $r$, only finitely many terms have $W=i-2j\ge r$. It is a
ring containing $K[X^{\pm1},\eta]$; for $f\ne0$ let $W(f)$ be the largest weight of its terms
and $\ell(f)$ the sum of the terms of that weight. Then $\ell(fg)=\ell(f)\ell(g)$ and
$W(fg)=W(f)+W(g)$, and $1+\varepsilon$ is invertible in $\mathcal A$ when $W(\varepsilon)<0$.
\begin{lemma}\label{coord}
Let $\gamma_2,\dots,\gamma_5$ and $\lambda$ be as in Lemmas~\ref{left} and~\ref{corner}, and put
$\zeta:=z-cv$. Then $K[z,v]=K[\zeta,v]$. As polynomials in $\zeta,v$, $\hat P$ has degree at
most $m$ in $v$ and total degree $7m$ with homogeneous part of degree $7m$ equal to
$\lambda_P(\zeta+cv)^m\zeta^{6m}$; $\hat Q$ has degree at most $n$ in $v$ and total degree $7n$
with homogeneous part of degree $7n$ equal to $\lambda_Q(\zeta+cv)^n\zeta^{6n}$; and
\[
\hat P_\zeta\hat Q_v-\hat P_v\hat Q_\zeta=-J\,v^4 .
\]
\end{lemma}
\begin{proof}
Since $\zeta$ is homogeneous of degree $1$ in $z,v$, the change of coordinates preserves total
degrees and homogeneous parts, which gives the statements on the total degree by
Lemma~\ref{left}, with $z(z-cv)^6=(\zeta+cv)\zeta^6$. Since $d\zeta\wedge dv=dz\wedge dv$, the
bracket is unchanged. It remains to see that $\hat P$, written as $\sum p_{ab}z^a\zeta^b$, has
$a\le m$ (this is equivalent to $\deg_v\le m$ in the coordinates $\zeta,v$, as $z=\zeta+cv$), and
likewise for $\hat Q$.

In $\mathcal A$ the element $Y$ is $\lambda X^{-1}(1+u)$ with $u:=\lambda^{-1}\eta X$, $W(u)=-1$;
it is invertible. The assignment $v\mapsto Y^{-1}$,
$z\mapsto X^7Y^6-\sum_{s=2}^5\gamma_sY^{6-s}$ defines a ring morphism $K[z,v]\to\mathcal A$ which
sends $\hat P$ to $P_1$ and $\hat Q$ to $Q_1$, because
$P(x,y)=\hat P\bigl((x-\sum\gamma_sy^{-s})y^6,y^{-1}\bigr)$ in $K[x,y^{\pm1}]$. Since
$X^7Y^6=\lambda^6X(1+u)^6$, $cY^{-1}=\lambda^6X(1+u)^{-1}$ and $W(Y^{6-s})=s-6<0$, the image of
$z$ is $\lambda^6X+(\text{terms of }W\le0)$ and the image of $\zeta$ is
\[
\lambda^6X\bigl((1+u)^6-(1+u)^{-1}\bigr)-\sum_{s=2}^5\gamma_sY^{6-s}
=7\lambda^5\eta X^2+(\text{terms of }W\le-1).
\]
Hence the image of $z^a\zeta^b$ has leading term a non-zero multiple of $\eta^bX^{a+2b}$, of
weight $a$, and these monomials are distinct for distinct $(a,b)$. Therefore, for a non-zero
polynomial, the value of $W$ on the image of $\sum c_{ab}z^a\zeta^b$ is
$\max\{a:c_{ab}\ne0\}$, and Lemma~\ref{corner} gives $a\le m$ for $\hat P$ and $a\le n$ for
$\hat Q$.
\end{proof}

\section{The finite system}
Let $(U,V):=(\hat P,\hat Q)$ if $(m,n)=(3,2)$ and $(U,V):=(\hat Q,\hat P)$ if $(m,n)=(2,3)$.
Writing $x$ for $\zeta$, replacing $v$ by $v/c$ and dividing $U$, $V$ by their leading
constants, a pair as in the standing data yields in both cases a solution of the following
system.
\begin{enumerate}[label=(S\arabic*),leftmargin=3em]
\item $U=u_3v^3+u_2v^2+u_1v+u_0$ and $V=w_2v^2+w_1v+w_0$ with $u_i,w_i\in K[x]$,
$\deg u_i\le21-i$, $\deg w_i\le14-i$, and the homogeneous parts of degree $21$ of $U$ and
$14$ of $V$ are $(x+v)^3x^{18}$ and $(x+v)^2x^{12}$.
\item $U_xV_v-U_vV_x=-J'\,v^4$ with $J'\in K^\times$.
\end{enumerate}
For $(m,n)=(2,3)$ the bracket changes sign, which is absorbed in $J'$. In particular $u_3$ and
$w_2$ are monic of degrees $18$ and $12$, and the coefficients of $x^{19},x^{20},x^{21}$ in
$u_2,u_1,u_0$ are $3,3,1$, those of $x^{13},x^{14}$ in $w_1,w_0$ are $2,1$. The coefficients of
$v^4,v^3,v^2,v,1$ in (S2) are
\begin{align}
&2u_3'w_2-3u_3w_2'=-J',\tag{E4}\\
&u_3'w_1+2u_2'w_2-3u_3w_1'-2u_2w_2'=0,\tag{E3}\\
&u_2'w_1+2u_1'w_2-3u_3w_0'-2u_2w_1'-u_1w_2'=0,\tag{E2}\\
&u_1'w_1+2u_0'w_2-2u_2w_0'-u_1w_1'=0,\tag{E1}\\
&u_0'w_1-u_1w_0'=0.\tag{E0}
\end{align}
Let $E:=\mathbb Q(a)$ with $a^6-2a^5-8a^4+10a^3+12a^2-48a+80=0$ (an irreducible polynomial),
a number field of degree $6$. The ancillary file \texttt{leading\_pair\_147.txt} gives
$w_2^*=x^{12}+\sum_{i=0}^{10}c_ix^i$ with $c_i\in E$; let $u_3^*$ be the polynomial part of
$(w_2^*)^{3/2}$, that is, the monic polynomial of degree $18$ with
$\deg\bigl((u_3^*)^2-(w_2^*)^3\bigr)\le17$.
\begin{lemma}\label{normal}
\begin{enumerate}[label=(\alph*)]
\item One has $\deg\bigl((u_3^*)^2-(w_2^*)^3\bigr)=7$, $2u_3^{*\prime}w_2^*-3u_3^*w_2^{*\prime}$ is a
non-zero constant $-J^*$, $c_{10}\ne0$, and $c_8/c_{10}^2$ generates $E$ (the representative is normalised by
$c_9=c_{10}$, which is not used).
\item If \textup{(S1)--(S2)} has a solution, then there are a field embedding $\sigma\colon E\to
K$ and a solution with $u_3=\sigma(u_3^*)$, $w_2=\sigma(w_2^*)$, $J'=\sigma(J^*)$,
$u_0(0)=w_0(0)=0$, and no term of degree $14$ in $u_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is an exact computation in $E[x]$ (ancillary script; the minimal polynomial of
$c_8/c_{10}^2$ over $\mathbb Q$ is irreducible of degree $6$).

(b) The system is preserved by: adding constants to $U$ and $V$; replacing $U$ by $U-\alpha V$
(the homogeneous part of degree $21$ of $U$ is unchanged, as $\deg V=14$); the translation
$x\mapsto x+\tau$; and the scaling $U\mapsto\nu^{-21}U(\nu x,\nu v)$,
$V\mapsto\nu^{-14}V(\nu x,\nu v)$, $\nu\in K^\times$, which preserves (S1) and replaces $J'$ by
$\nu^{-29}J'$ and the coefficient of $x^i$ in $w_2$ by $\nu^{i-12}$ times itself. Using the translation, then $U\mapsto U-\alpha V$, then the
addition of constants, we may assume that $w_2$ has no term of degree $11$, that $u_0$ has no term of degree
$14$ (the coefficient of $x^{14}$ in $w_0$ is $1$) and that $u_0(0)=w_0(0)=0$; the scalings
preserve these conditions.

Put $D:=u_3^2-w_2^3$ and $W:=2u_3'w_2-3u_3w_2'$, so that $(u_3^2/w_2^3)'=u_3W/w_2^4$. Since $u_3^2$
and $w_2^3$ are monic of degree $36$, $D/w_2^3$ has a zero at infinity. If $W=-J'$ is constant,
the order at infinity of $(D/w_2^3)'=-J'u_3/w_2^4$ is $30$, so $D/w_2^3$ has order $29$ there:
$\deg D=7$ and $J'=29d_7$, where $d_7$ is the leading coefficient of $D$. Conversely, if
$\deg D\le7$, then $u_3W/w_2^4$ has order at least $30$ at infinity, so $W$ is constant, equal
to $-29d_7$. Moreover $u_3$ is determined by $w_2$, as the polynomial part of $w_2^{3/2}$. Write
$w_2=x^{12}+\sum_{i=0}^{10}b_ix^i$. The leading pairs $(u_3,w_2)$ of solutions of (S1)--(S2)
normalised as above therefore correspond to the points $(b_0,\dots,b_{10})$ at which the
coefficients of $x^8,\dots,x^{17}$ of $D$ vanish and $d_7\ne0$. There are at most $174$ such
points with $d_7=1$. Indeed, $W=-J'$ vanishes at no point of $K$, while it vanishes at a
multiple root of $w_2$ or of $u_3$ and at a common root of $w_2$ and $u_3$; so $w_2$ and $u_3$
have simple roots and no common root, and $(w_2^3,u_3^2)$ is a Davenport--Zannier pair with
passport $\bigl((3^{12}),(2^{18})\bigr)$ in the sense of \cite[Definition 1.2]{PZ}: here
$n=36$, $p=12$, $q=18$, $\deg(w_2^3-u_3^2)=7=(n+1)-(p+q)$, and the conditions of
\cite[Assumption 1.1]{PZ} hold ($\gcd(3,2)=1$ and $p+q\le n+1$). The eleven equations considered here (the
vanishing of the coefficients of $x^8,\dots,x^{17}$ of $D$, and $d_7=1$) are defined over
$\mathbb Q$, so it suffices to count their solutions over $\mathbb C$: a
zero-dimensional system defined over $\mathbb Q$ has its solutions in $\overline{\mathbb Q}$,
and the same number of them in $K$. By \cite[Proposition 1.4]{PZ}
(established in \cite{PZ1}; a consequence of Riemann's existence theorem, see
\cite{Zannier,APZ}), the classes of such
pairs under $(\tilde P,\tilde Q)=(\theta\,P(\alpha x+\beta),\theta\,Q(\alpha x+\beta))$, $\theta\alpha\ne0$, are in bijection
with the weighted bicolored plane trees of this passport. In such a tree every edge has
weight $1$ or $2$ (an edge of weight $3$ would end at a white vertex of degree, that is total weight, at
least $3$),
and since the $29$ edges have total weight $36$, exactly $7$ edges have weight $2$; each of them
joins a white leaf to a black vertex whose other edge has weight $1$, and the other black
vertices carry three edges of weight $1$. Deleting the $7$ white leaves and the white vertices
with two edges of weight $1$, which only subdivide edges, gives a bijection with the plane trees having $7$
leaves and $5$ vertices of degree $3$, that is, with the triangulations of a heptagon up to
rotation; there are $42/7=6$ of them, since no triangulation of a heptagon is invariant under
a non-trivial rotation. Finally, in a class the normalisations ($w_2$ monic without term of
degree $11$, $d_7=1$) leave at most $29$ pairs: $d_7$ is multiplied by $\alpha^{-29}$ when the
pair is made monic again, and then $\beta$ is determined. As a computational confirmation,
the $11$ equations with $d_7=1$ define an ideal of dimension $0$ and degree $174$ modulo three
primes (Singular \cite{Singular}, ancillary script).

On the other hand, by (a), for each of the $6$ embeddings $\sigma$ and each of the $29$ values
of $\nu$ with $\nu^{29}=\sigma(J^*)/29$, the scaling with parameter $\nu$ of
$(\sigma(u_3^*),\sigma(w_2^*))$ is such a point with $d_7=1$; for it $b_{10}=\nu^{-2}\sigma(c_{10})$
and $b_8/b_{10}^2=\sigma(c_8/c_{10}^2)$. These $174$ points are distinct: distinct embeddings
take distinct values on the generator $c_8/c_{10}^2$ of $E$, and for a fixed $\sigma$ the
conditions $\nu_1^{-2}=\nu_2^{-2}$ and $\nu_1^{29}=\nu_2^{29}$ give $\nu_1=\nu_2$. Hence they
are all the points with $d_7=1$. A normalised solution of (S1)--(S2) has $d_7=J'/29\ne0$; after a
scaling it has $d_7=1$, so its leading pair is one of these points, and applying the inverse
of the scaling which produced that point from $\sigma(u_3^*,w_2^*)$ gives the solution of the
statement.
\end{proof}
\begin{proposition}\label{nosol}
For every embedding $\sigma\colon E\to K$, the system \textup{(S1)--(S2)} with
$u_3=\sigma(u_3^*)$, $w_2=\sigma(w_2^*)$, $J'=\sigma(J^*)$, $u_0(0)=w_0(0)=0$ and no term of degree
$14$ in $u_0$ has no solution.
\end{proposition}
\begin{proof}[Proof (exact computation)]
It suffices to treat the system with coefficients in $E$ and to show that the polynomials
obtained below generate the unit ideal over $E$: applying $\sigma$ to a relation
$1=\sum h_if_i$ gives the statement for $\sigma$. The unknowns are the coefficients of
$u_2,u_1,u_0,w_1,w_0$ below their prescribed leading terms: $19+20+19+13+13=84$ unknowns. Each
of (E3), (E2), (E1) is, coefficient by coefficient, a system of linear equations with matrix
over $E$: (E3) in the coefficients of $u_2,w_1$; then (E2) in those of $u_1,w_0$; then (E1) in
those of $u_0$; the right-hand sides depend on the solutions of the previous steps. Reducing
each matrix to echelon form expresses the pivot unknowns through the others, and the rows
without pivot give \emph{conditions}, polynomials with coefficients in $E$ in the unknowns which
remain free, which vanish on every solution. Carrying this out (ancillary script): (E3), in
$32$ unknowns, has rank $29$, leaves (for the pivot choice of the script) the coefficients of $x^{12}$ in $u_2$ and of $x^{11},x^{12}$
in $w_1$ free and gives no condition; (E2), in $33$ unknowns, has rank $30$, leaves the
coefficients of $x^{11},x^{12},x^{13}$ in $w_0$ free and gives no condition; (E1) determines
$u_0$ and gives $13$ conditions; finally the coefficients of (E0) give $33$ conditions. These
$46$ polynomials, of degrees $3$ and $4$ in the six free unknowns, generate the unit ideal
(Gr\"obner basis over $E$, Singular); the $13$ conditions coming from (E1) already do, and in
fact $1$ is an $E$-linear combination of these $13$ cubic polynomials (comparison of ranks of
their coefficient matrix over $E$, with and without the constant vector; ancillary script).
\end{proof}
As an independent confirmation, the script builds the full normalised system ($84$ unknowns,
$126$ equations) by direct expansion modulo the prime $p=536853127$, at which the defining
polynomial of $E$ has six roots, and finds it inconsistent at each of them. As a check of the
procedure, it applies the same elimination to a pair $(U,V)$ with $u_3=u_3^*$, $w_2=w_2^*$ and
randomly chosen lower coefficients, with the right-hand side of (S2) replaced by its bracket:
the conditions then vanish at the chosen values, and no longer all do so after the right-hand
side is modified.

\begin{proof}[Proof of Theorem~\ref{main}]
A pair as in the standing data gives a solution of (S1)--(S2) by
Lemmas~\ref{roots}--\ref{coord}, hence one as in Lemma~\ref{normal}(b), contradicting
Proposition~\ref{nosol}.
\end{proof}

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} the reduction of
Theorem~\ref{main} to Proposition~\ref{nosol} (Lemmas~\ref{roots}--\ref{normal}). The inputs
are (D1), which rests on \cite[Proposition 6.1, Theorem 7.6(2), Remark 3.1]{GGV1}, and
\cite[Theorem 2.6, Remarks 1.8, 2.5, 2.10, Corollaries 5.7, 7.4, Propositions 1.13, 2.1, 3.7,
3.9, 5.13, 5.14, 5.16, 5.17, 5.18, 5.19]{GGV1} and \cite[Proposition 1.4]{PZ}, as indicated. The condition on
$\operatorname{Succ}_P(1,0)$ in the standing data is the one of
\cite[Corollary 5.21(4)]{GGV1}, which is established there for the standard pairs attached
to a minimal counterexample; the theorem is stated under this condition.
\item \textbf{Verified by exact computation:} Proposition~\ref{nosol}; Lemma~\ref{normal}(a);
the count of leading pairs in its proof modulo three primes (the bound $174$ itself is derived
from \cite{PZ}, as indicated); the expansions in Lemma~\ref{coord} and the
Jacobian in Lemma~\ref{left} (ancillary files \texttt{verify\_147.py} and
\texttt{leading\_pair\_147.txt} in the folder \texttt{anc}; SymPy, python-flint, PARI, and
Singular for the Gr\"obner bases, for which the script writes the input files). The result
depends on the correctness of these computations.
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself; on the other shapes of maximal degree $147$ in \cite{GGV4}; a new bound on
the degree of a counterexample. The completeness of the list of \cite{GGV4} is not
re-examined.
\item \cite[Corollary 7.4]{GGV1}, on which Lemma~\ref{left} rests, is stated in \cite{GGV1}
with the indication that its proof mimics that of Corollary 7.2, using
\cite[Proposition 7.3]{GGV1}, whose proof mimics that of Proposition 7.1; it is applied here to Laurent
translates, as in \cite[Section 8]{GGV1} and \cite{GGHV22}. The references \cite{GGV4} and
\cite{GGHV22} are cited in their arXiv versions.
\item The argument has been prepared by the author with AI assistance (Claude, Anthropic).
Nothing in this note has been checked by a third party; it has not been validated by
professionals.
\end{itemize}

\end{document}